\documentclass[11pt,letterpaper]{article}
\usepackage[top=.88in,bottom=.86in,left=.92in,right=.92in,headheight=14pt,headsep=12pt]{geometry}
\usepackage{tikz}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,microtype,fancyhdr}
\definecolor{deep}{HTML}{164E52}
\usepackage[colorlinks=true,linkcolor=deep,urlcolor=deep,citecolor=deep,pdftitle={Reading a conserved thermal register},pdfauthor={}]{hyperref}
\pdfinfoomitdate=1\pdftrailerid{}\pdfsuppressptexinfo=15
\newcommand{\E}{\mathbb E}\newcommand{\Z}{\mathbb Z}
\newcommand{\cH}{\mathcal H}\newcommand{\TV}{\mathrm{TV}}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.} }
\newcommand{\start}[1]{\clearpage\section{#1}}
\begin{document}
\thispagestyle{plain}
\noindent{\Large\bfseries\color{deep} Reading a conserved thermal register}\par
\vspace{4pt}\noindent{\large One noisy write, separated current reports, and the cost of an exact origin}
\vspace{4pt}
\begin{abstract}\noindent
A classical chain of $d$ integer rotors has $2^d$ dynamically disconnected sectors. These sectors do not constitute $d$ writable bits if the blank register is already thermal. For a binary write and an unobserved closed hold, the enduring capacity is $C=1-h$ bits per dry site, where $h$ is the entropy rate of the equilibrium charge. A destructive read measures the signed current at designed contacts. For fixed off-half offset, fixed positive temperature and any rate below $C$, a constant number of well-separated $d$-bit reports from one specimen suffices, with polynomial construction and decoding and exponentially small maximal message error. The clean rate thresholds satisfy $0<C_1<C_2<\cdots<C$. Approaching $C$ within $\epsilon$ costs order $\log(1/\epsilon)$ reports; identifying the entire uniform stored charge costs order $\log(d/\epsilon)$ instead. In one calibrated discrete Gaussian, two reports leave more than $0.08082$ bits/site below the full-charge capacity at every depth. These are limits for the specified reports, not lower bounds for arbitrary trajectory readers.
\end{abstract}
\section{One write, three decision problems}
Suppose a writer cannot first inspect or reset a thermal specimen. It writes a command $g$. The conserved charge at the start of readout is $\Theta=g+Z_0$, where $Z_0$ is the specimen's unknown equilibrium charge. A counter records the change from this starting charge, not its value. After sufficient separation, its reports look like $\Theta-Z_s$ with fresh equilibrium endpoint charges $Z_s$. Repeating the read can locate $\Theta$; it cannot retrospectively supply a second blank specimen.
\begin{center}\small
\begin{tabular}{@{}p{.27\linewidth}p{.28\linewidth}p{.37\linewidth}@{}}\toprule
Quantity to recover & Resource in the clean model & What the result means\\\midrule
Coded message at fixed $0<R<C$ & $K=K(p,R)$ reports & Uniform in deterministic closed hold; maximal error $e^{-\Omega(d)}$.\\[4pt]
Entire fair stored charge $\Theta$ & $K=\Theta_p(\log(d/\epsilon))$ ideal reports & Error at most $\epsilon\le1/2$; at fixed $K$, success tends to zero.\\[4pt]
Uncoded fair command $g$ & Even the exact $\Theta$ is insufficient & Best success at most $\max\{p(\mathrm{even}),p(\mathrm{odd})\}^{d}$.\\\bottomrule
\end{tabular}
\end{center}
\noindent Here and below the unit of output is a complete modular total, not one jump or one yes/no answer. A reader who retains all arrival times has a different statistical experiment. At exact half offset the storage threshold is zero; the rate and sample-complexity statements are not uniform as offset or temperature varies.

\lead{Microscopic and operational precedents}
The local move is not a new fragmentation mechanism. Sala, You, Hauschild and Motrunich study the $(q,-p,q)$ family of modulated rotor symmetries, including the present stencil and closely related charge strings \cite{sala}. Here the object is a classical unbounded product-Metropolis register, with adjacent anchors, controlled writes, and a declared read channel. Goldfeld, Bresler and Polyanskiy already formulate thermal information storage by message recovery in a stochastic spin system \cite{goldfeld}. The geometry, arithmetic noise and measured current here differ. Counting sectors is not a coding proof.

\start{The register and its exact address}
Index two anchors by $-1,0$ and $d\ge1$ dry sites by $1,\ldots,d$. Each coordinate takes values in $\Z$. At equilibrium the coordinates are independent with
\[
 p(n)=Z^{-1}\exp[-(n-u)^2/(2T)],\qquad \mu=p^{\otimes(d+2)}, \quad T>0 .
\]
During the hold, each legal consecutive triple admits both signs of $(2,-1,2)$; each anchor admits both unit signs. Each sign is proposed at rate one and takes the usual Metropolis acceptance $\min(1,\mu(x')/\mu(x))$. No move crosses the far boundary. One message determines a binary vector added once to the dry coordinates of one draw from $\mu$. No state, transcript, or hold duration is reported. Hold times are deterministic and independent of the word.

Set $F_0=0,F_1=1,F_{i+1}=F_i-4F_{i-1}$, $w_i=F_i/2^i\bmod1$, with $w_{-1}=w_0=0$. Define
\begin{equation}
 \cH_d=2^{-d}\Z/\Z,\qquad Q_d(x)=\sum_{i=1}^d w_i x_i\in\cH_d. \label{eq:address}
\end{equation}
The relation $2w_i=w_{i-1}-2w_{i-2}$ makes every hold move neutral. Killing the two anchor generators in the integer presentation leaves a triangular matrix with diagonal $2$ and determinant $2^d$. Since $F_d$ is odd, $w_d$ has order $2^d$. The quotient therefore equals $\cH_d$ and, because every legal edge has strictly positive rates in both directions, the fibers of $Q_d$ are exactly the communicating classes. For a binary word its deepest bit is determined modulo $\cH_{d-1}$; subtract it and descend. This gives a bijection to cyclic addresses, not an XOR-group isomorphism.

There are two different operations on consecutive depths. The first embeds the first $j$ weights into $\cH_{j+1}$ and adds an independent last digit. The second, a group map $P:\cH_j\to\cH_{j-1}$, sends $w_i$ to $w_{i-1}$ and removes the \emph{first} raw digit. To see this, lift the odd root $U$ of $U^2-U+4=0$ successively modulo powers of two; exactly one lift works since the derivative is odd. The second root $V=1-U$ is divisible by four; $F_i-UF_{i-1}=V^{i-1}$. Hence $P=2U^{-1}$ on dyadic fractions, with kernel $\{0,1/2\}$. Simply multiplying by two without the unit correction is not in general this projection.
\lead{Thermal read margin}
Let $p_j$ be the equilibrium law of $Q_j$, $h_j=H(p_j)$ in bits and $h_0=0$. The information from adding one fair first-site bit and observing the charge is
\[
 b_j=1+h_{j-1}-h_j=\mathrm{JS}_2(p_j,p_j(\cdot+1/2)).
\]
Mixing the two shifts makes both lifts in each fiber equally likely. Adding the next independent raw digit can only reduce this bit information, so $b_j\downarrow C=1-\lim h_j/j$ by telescoping and averaging. At half offset reflection makes parity fair; induction from the deepest parity shows $p_j$ is uniform. Off half the strict entropy deficit (including that of the folded law for one report) is proved in Appendix~\ref{ap:positive}. The raw one-site entropy can exceed one; $1-H(p)$ is only a lower bound.

\start{What the instrument sees}
After the hold turn on reversible unit contacts at a set $S$ of dry sites, including the tip. These contacts really change the specimen. They propose each sign at rate $\eta\in(0,1]$; all original clocks continue. An accepted extra mark has a site and a sign. Starting at zero, the counter keeps the signed sum $J_t$ of their weights. On every path
\[
 J_t=Q_d(X_t)-Q_d(X_{\rm start}),\qquad O_s=-J_{s\tau}.
\]
The counter is never reset. Opposite jumps at different sites can cancel in an unweighted signed tally but not in the charge: at sites 1 and 2, $+w_1-w_2=1/4$. Thus this instrument may export a single modular number per date only because it used local tags internally. A bare count of all events does not implement it.

\lead{From dynamics to a shared-write channel}
Write $\gamma$ for a positive lower bound on the equilibrium $L^2(\mu)$ gap of the actual read generator. Take $\tau=Ld/\gamma$. For any desired fixed exponential accuracy choose a sufficiently large constant $L$ depending on $p$ and the desired exponent. For each word, uniformly in its closed hold, the original draw and $K$ read endpoints have joint TV distance at most $O(K e^{-c d})$ from $K+1$ independent equilibrium configurations. Indeed, truncate the original energy and that of each prospective preceding equilibrium endpoint to $\sum_i(x_i-u)^2\le A(d+2)$. Its complement has mass $e^{-\Omega(d)}$ with tunable exponent. The $L^2$ density of each such point, also after a binary write, is at most $e^{Bd}$. The closed evolution contracts this norm; one read interval drives TV from $\mu$ to at most $\frac12 e^{Bd-\gamma\tau}$. Telescope the conditional transition kernels against the ideal independent points. Merely equilibrating the \emph{marginal} endpoint would not give this joint comparison.

{\centering
\begin{tikzpicture}[every node/.style={font=\small},>=stealth]
\node[draw=deep,rounded corners,fill=deep!5,inner sep=5pt] (g) at (0,0) {command $g$};
\node[draw=deep,rounded corners,fill=deep!10,inner sep=5pt] (t) at (3.0,0) {held charge $\Theta$};
\node[draw=deep,rounded corners,inner sep=3pt] (a) at (6.65,.32) {$O_1=\Theta-Z_1$};
\node[draw=deep,rounded corners,inner sep=3pt] (b) at (6.65,-.32) {$O_K=\Theta-Z_K$};
\draw[->,deep] (g)--node[above,font=\scriptsize] {$+Z_0$}(t);
\draw[->,deep] (t.east)--(a.west);\draw[->,deep](t.east)--(b.west);
\end{tikzpicture}\par}
\noindent The resulting ideal experiment for a single word $g$ is exactly
\begin{equation}
 O_s=g+Z_0-Z_s,\quad s=1,\ldots,K;\qquad Z_0,\ldots,Z_K\ \stackrel{\rm iid}{\sim}p_d. \label{eq:channel}
\end{equation}
Only the read noises are resampled. Let $V_s=Z_0-Z_s$, $D=(V_2-V_1,\ldots,V_K-V_1)$. In coordinates $(O_1,D)$ the side information is input-independent. For fair $G$, $O_1$ is uniform independent of $(V_1,D)$; for any input $H(O_1\mid D)\le d$. Thus
\begin{equation}
 c_{K,d}=\frac1d\max I(G;O_1,\ldots,O_K)=1-\frac{H(V_1\mid D)}{d},\quad
 C_d=1-\frac{h_d}{d}. \label{eq:thresholds}
\end{equation}
$C_d$ uses the exact held charge, not a collection of reports. For $K=0$ put $c_{0,d}=0$. Conditional on fair $\Theta=G+Z_0$, the $K$ reports \emph{and $G$} are independent samples of $\Theta-Z$. Conditional on $G$ alone the reports generally are not independent. We use both descriptions; confusing them changes the channel.

\lead{Resources}
Appendix~\ref{ap:gap} gives a placement of order $d/\log d$ sites with $1/\gamma$ polynomial. For fixed $K$ this implements \eqref{eq:channel} in polynomial physical time $KLd/\gamma$, using $Kd$ exported bits. The expected number of extra proposals is $2|S|\eta K\tau$; background clocks still fire. Neither constant reports nor one counter means constant physical work.
\start{Why entropy is an operational threshold}\label{sec:aep}
For fixed $K$ let $n_K=\lim_{d\to\infty}H(V_1\mid D)/d$ and $C_K=1-n_K$. We show existence and explain why a rate threshold holds on one long, spatially correlated register. No independent blocks of \emph{observed charges} are assumed. In this section $\log$ in information quantities means $\log_2$.

\lead{Two integers per block}
Normalize a row from its deepest end. With raw digit $x$ and incoming pair $(a,b)$ set $e=(x+a)\bmod 2$, $t=(x+a-e)/2$ and replace the pair by $(b+t,-2t)$. The emitted bits are the unique address in \eqref{eq:address}. The matrix of the homogeneous update is $\left(\begin{smallmatrix}1/2&1\\-1&0\end{smallmatrix}\right)$, with distinct unit-modulus eigenvalues. Its powers are uniformly bounded, so all carry coordinates in a zero-started run are at most a fixed constant times $\sum_i(|x_i|+1)$. A window ending at shallower boundary $s$ leaves a residual $a'w_s+b'w_{s-1}$; within the window its own local charge is unchanged by discarding these terminal integers.

For a vector of $q$ row charges built from independent spatial columns, split space into length-$l$ blocks and one remainder. Record in each block the local phase vector $A$ and all $2q$ terminal integers $T_b$ after zero-start normalization. These descriptors are independent across blocks; the $q$ coordinates inside a block need not be. Conditional on all terminals, concatenate the canonical bits and add the now known translations. The result is injective on the local phase vectors, including restricted supports. The sum of the block entropies $H(A\mid T_b)$ therefore lower-bounds the global entropy; the sum of $H(A,T_b)$ upper-bounds it. The carry estimate gives $H(T_b)=O(q\log(l+2))$ (code sign and compare each absolute coordinate of mean $O(l)$ with a geometric law). With $q$ fixed, the per-site brackets coalesce as $l\to\infty$, proving existence of a spatial entropy rate.

\lead{Both tails}
For full charge law $P_d$, conditioning and injectivity give the second of the following bounds; deterministic grouping gives the first. The products also include the remainder:
\begin{align*}
 \sum P_d^{1-s}&\le\prod_{\rm blocks}\sum_{a,t}\Pr(A=a,T_b=t)^{1-s},\\
 \sum P_d^{1+s}&\le\prod_{\rm blocks}\E_{T_b}\sum_a\Pr(A=a\mid T_b)^{1+s}\qquad(0<s<1).
\end{align*}
For the second bound use convexity before factoring. For fixed $l$ the base-two log slopes at zero are $H(A,T_b)$ and $-H(A\mid T_b)$; finite Gaussian small-order power sums dominate the first derivative, finite conditional entropy the second. Choose $l$ large for strict entropy slack, then a small $s$ and apply exponential Markov. Thus each normalized sample surprisal concentrates at its spatial rate with exceptional probability $e^{-\Omega(d)}$ for any fixed positive tolerance. This applies to both the $V$ and $D$ bundles, including their common raw rows. Subtracting the two surprisals on the \emph{same} sample gives the assertion for $-\log\Pr(V_1\mid D)/d$ and identifies $n_K$. The empty bundle has entropy zero.

\lead{Two converses, different observers}
At rate $R>C_K$, for atypical conditional noise pay its exponentially small probability. On the remaining event each conditional noise atom is at most $2^{-(n_K-\delta)d}$. For each $D$, summing decoder probabilities over all words and scalar outputs costs at most $2^d$, then divide by $2^{\lfloor Rd\rfloor}$. This gives exponentially small average success, even for randomized decisions on the $K$ reports. With exact $\Theta$ use the scalar AEP with $h$ instead. At long closed hold the reversible semigroup converges in $L^2$ to projection on $Q_d$; written densities have finite $L^2$ norm. The limiting full state is drawn from $\mu(\cdot\mid\Theta)$ after drawing $\Theta$. Finitely many words at each $d$ allow a common finite hold making every word law exponentially close to this kernel. Thus above $C$ even the full state fails at a sufficiently long hold, not necessarily immediately after writing.

\start{A polynomial decoder for messages, not just charge}
For a fixed $0<R<C_K$ select constants $n_K<b<1-r$, $r r_o>R$, $r_o<1$. All bit-complexity bounds assume fixed polynomial-time computable $T,u$ and positive strict-rate margins. They are polynomial in $d$, not uniform as $K$ increases or $R\uparrow C$. The same construction with the scalar charge and threshold $1-h$ works when $\Theta$ is available. Here the code uses the reports themselves.

\lead{A block observes a diagonal translate}
Take $l=B\lceil\log_2 d\rceil$, $k=\lfloor rl\rfloor$. Canonicalize each full report separately. In a window its local vector equals $x\mathbf1+V+v$, with local command $x$, clean block noise $V$ from the $K+1$ raw rows, and $v\in S_l^K$ where
\[
 S_l=\{a w_l+b' w_{l-1}: |a|,|b'|\le J\},\qquad J=\lceil d^E\rceil.
\]
Indeed incoming carries translate the block precisely by their two boundary weights. A single high-probability event bounds every incoming pair: the sum of all absolute raw digits is $O_p(d)$ except with probability $e^{-\Omega(d)}$; include the bounded commands. Use fixed $E$ large enough. The carries can depend arbitrarily on the data and commands.

Approximate the one-site Gaussian by a finite dyadic law to TV $2^{-2l}/[(K+1)l]$ by tail truncation and bounded precision. Convolve the \emph{joint} difference bundles on $\cH_l^K$, not independent difference coordinates. The resulting rational $q_l$ is within $2^{-2l}$ of the true block law. For each side difference tuple keep its top $2^{\lfloor bl\rfloor}$ first-coordinate atoms. Let $A$ be the set thus kept. Conditional equipartition and optimality under $q_l$ give $q_l(A^c)=e^{-\Omega(l)}$ on average over differences. A candidate accepts on $x\mathbf1+A+S_l^K$.

\lead{A code that tolerates every allowed carry}
Put $\Delta=S_l-S_l$ and $W(t)=q_l(t\mathbf1+A+\Delta^K)$. At any fixed vector and fixed nuisance shift the differences do not depend on $t$. Thus the average $\bar W$ over scalar $t$ is at most $2^{bl}(4J+1)^{2K}/2^l$. Choose $M=2^{k+1}$ inner words greedily: add an unused address minimizing its summed incoming and outgoing $W$ against all previously chosen ones. With $j$ old words the increment is at most $2j\bar W/(1-M/2^l)$ by averaging. Drop the half with largest outgoing sums. Each retained word then has total outgoing interference at most $2(M-1)\bar W/(1-M/2^l)$. Taking $Br>1$ and $B(1-r-b)>2KE$ makes this exponentially small in $l$. For each word the event
\[
  V\notin A\quad\text{or}\quad V\in(y-x)\mathbf1+A+\Delta^K\ \text{for some rival }y
\]
contains all possible errors for any allowed incoming pair. Its true probability is $e^{-\Omega(l)}$ after one TV comparison. All searches, arrays of size at most $2^{Kl}$, and rational bit lengths are polynomial at fixed parameters.

\lead{Use independent certificates, not independent decisions}
On $n=\lfloor d/l\rfloor$ blocks, encode the evaluations of a polynomial of degree $<\lfloor r_o n\rfloor$ over $\mathrm{GF}(2^k)$; $2^k\ge n$ eventually. Write each symbol's local binary address; set remainder commands to zero. Finite-field construction and unique interpolation with an error locator are polynomial. For each message the bad events just defined depend only on disjoint raw blocks. For any small $\zeta<(1-r_o)/2$ their sum exceeds $\zeta n$ with probability at most $2^n e^{-\Omega(l\zeta n)}=e^{-\Omega(d)}$. Add the global carry and coupling exceptions without conditioning. The outer code corrects the remaining hard errors. This proves exponential \emph{maximal} reliability below $C_K$. No decoding guarantee at equality follows.

\start{The price of a missing report: bounds at every depth}
Work first in the ideal fair-input experiment. Write $Y=O_{1:K}$ and let $A,B$ be two further emissions. Define $a_{K,d}=H(\Theta\mid Y)/d$ and $\delta_{K,d}=C_d-c_{K,d}$. Exchangeability with $G$ and independence given $\Theta$ imply
\begin{align}
 \delta_{K,d}&=I(\Theta;A\mid Y)/d=a_{K,d}-a_{K+1,d},\nonumber\\
 c_{K+1,d}-c_{K,d}&=I(A;B\mid Y)/d. \label{eq:ledger}
\end{align}
Indeed $H(A\mid\Theta,Y)=h_d$ and $H(A\mid Y)=d-I(G;Y)$. At finite $d$ with positive nonuniform $p_d$, the diagonal excess in the joint law of $(A,B)$ conditional on $Y=y$ is $\operatorname{Var}(p_d(\Theta-b)\mid y)>0$ at $(b,b)$. This proves strict gain but does not yet prove that the gain survives division by $d$.

\lead{Expose common fair bits across the old read rows}
For $K\ge1$ an old spatial column $v\in\Z^K$ has mass $f(v)=\prod_s p(v_s)$. Let $e=\mathbf1$. Place nonnegative weights $t(v)$ on edges $v\to v+e$ with $t(v-e)+t(v)\le f(v)$. The column has the exact representation $B_0+EL e$: put mass $2t(v)$ at $(E,B_0)=(1,v)$ and residual $f(v)-t(v-e)-t(v)$ at $(0,v)$; $L$ is an independent fair bit. This is a Bernoulli-part extraction \cite{weber}, along the diagonal rather than separately on each row. Write $r=2\sum t(v)$ and $\rho_K=\sup r$. Taking half the lesser endpoint mass gives
\[
 \rho_K\ge \sum_v\min(f(v),f(v+e))\ge \sigma^K,\qquad
 \sigma=\sum_n\min(p(n),p(n+1))\in(0,1).
\]
Use independent columns; disclose their flags and bases $S=(E_i,B_{0,i})_i$. All old charges share $U=\sum_i E_i L_i w_i$ on top of known bases. Given $(Y,S)$, $H_*=\Theta-U$ is known and the active bits remain independent and fair, by Haar translation. Thus $\Theta$ is uniform over $2^N$ distinct values, $N=\sum_i E_i$, by address injectivity. The average (not conditional on fixed reports) flag count is binomial. Even with this extra disclosure, exact success averages to $(1-r/2)^d$. For lists of size $M$, replace $2^{-N}$ by $\min(1,M2^{-N})$.

\lead{Convert origin uncertainty to payload loss}
Let $Z^\nu$ be a fresh charge with iid raw law $\nu$ and put $t_j'=H(Q_j(\nu))$. Then
\[
 I(U;U\pm Z^\nu\mid E)\ \ge\ r(d-t_d').
\]
For a fixed mask, chain over its active bits deepest first. Subtract the already revealed deeper bits. Applying $P^{i-1}$ kills all unresolved shallower shifts, maps $w_i$ to $1/2$, and leaves fresh noise at depth $d-i+1$ up to reflection. Mixing the two lifts therefore gives at least $1+t_{d-i}'-t_{d-i+1}'$ bits for that site. Average over the mask and telescope. For the fresh emission $A$, $I(S;A\mid Y,\Theta)=0$, so
\[
 d\,\delta_{K,d}\ \ge\ I(\Theta;A\mid Y,S)
   = I(U;U-Z^p\mid E)\ \ge\ rd C_d .
\]
Taking the supremum proves $\delta_{K,d}\ge C_d\rho_K$. Residual entropy alone would not imply this lower bound. Revealing $S$ on both sides of the second identity of \eqref{eq:ledger} would not be a valid monotonicity argument.

\start{Approaching capacity and exactly locating the origin}
At level $j$, give a decoder the true predecessor of $\Theta$ under $P$. Its two possible lifts are equiprobable, with projected read laws translates of $p_j$ differing by $1/2$ up to reflection. Their total variation is at least $b_j\ge C$ since equal-prior Jensen--Shannon information in bits is at most TV. The square-root overlap satisfies
\[
 B_j=\sum_x\sqrt{p_j(x)p_j(x+1/2)}\ \le\ \beta=\sqrt{1-C^2}<1
\]
off half. Indeed Cauchy--Schwarz gives $\TV^2+B_j^2\le1$. With $K$ independent emissions at the true origin, this overlap becomes $B_j^K$. Its half bounds binary Bayes error; it also bounds binary conditional entropy in bits, using $H_2(t)\le 2\sqrt{t(1-t)}$ and averaging over the observations. For the latter inequality one may differentiate in $z=|1-2t|$: the derivative of $\sqrt{1-z^2}-H_2((1-z)/2)$ changes sign once, from positive to negative, and the two endpoint values vanish. Conditioning on all reports is no worse than using just their projections. The chain over true predecessors gives $a_{K,d}\le\beta^K$.

Let $\delta_K=C-C_K$ and $C_0=0$. Together the inequalities show
\begin{align}
 C\sigma^K&\le\delta_K\le\beta^K,&
 \sum_{K=0}^{\infty}\delta_K&=1 \quad (u\notin\tfrac12+\Z). \label{eq:area}
\end{align}
The area is a sum over integer report counts. The partial sum through $M-1$ equals $1-a_{M,d}$ at finite depth, so after the spatial limit the missing tail is at most $\beta^M$. Only fixed-$K$ limits are needed. At balance all thresholds and deficits are zero and $a_{K,d}=1$; the area is zero, not one. Nothing here interchanges the spatial and thermal limits.

It follows that $\min\{K:C_K>C-\epsilon\}=\Theta_p(\log(1/\epsilon))$ as $\epsilon\downarrow0$. Combined with the code, any fixed $R<C$ therefore needs only a constant number of reports for exponentially reliable messages. By contrast, for the \emph{entire uniform origin}, even an arbitrary decision rule has
\begin{equation}
 \Pr(\widehat\Theta=\Theta)\le(1-\rho_K/2)^d,\qquad
 \Pr(\widehat\Theta_{\rm lift}\ne\Theta)\le d\beta^K/2 . \label{eq:exact}
\end{equation}
For the upper error estimate, test successive lifts. Any first mistake is a mistake in one of the tests evaluated at its true predecessor. A union bound suffices; there is no argument from independence after a wrong turn. For error $\epsilon\le1/2$ the converse requires $d\sigma^K\le 2[-\ln(1-\epsilon)]\le4\epsilon$. This proves the logarithmic report scale in $d/\epsilon$ and the linear scale in $d$ for an exponentially small error target. These are ideal-channel statements; growing $K$ or a stringent tolerance in the physical model must pay the actual $O(K e^{-cd})$ coupling error.

Even knowing $\Theta$ exactly does not reveal an uncoded uniform $G$. Its best success is $\max_z p_d(z)$: the posterior is just a translate of the original write noise. At each deepest site the raw digit must have a prescribed parity; for each compatible digit, the remaining charge has mass at most $\max p_{d-1}$. Iterating gives the bound in the opening table. Thus coded decoding can be reliable when neither exact uncoded writing nor exact origin recovery from the same outputs is reliable.
\start{Every fixed extra report buys an extensive gain}
A strictly positive finite-depth covariance does not imply $C_{K+1}>C_K$. Nor do positive deficits and convergence to $C$ exclude ties between successive rates. The distinction can be settled by separating two laws using a statistic of the fresh reports.

\lead{Shared versus independently redrawn origins}
Fix $K\ge1$. In the shared law $\mathsf P$, conditional on $Y$ the fresh reports $A,B$ use the same posterior draw of $\Theta$. Under $\mathsf N$ draw independent $\Theta^1,\Theta^2$ from the same posterior given $Y$, then produce independent emissions. The $Y$ law and the conditional marginals of $A,B$ agree. Thus $D_2(\mathsf P\Vert\mathsf N)=I(A;B\mid Y)$, where $D_2$ means ordinary KL in bits. In the shared law $A-B=W$ is the charge of iid differences of raw thermal digits, of one-site law $\nu=p*\widetilde p$. Write $h_\nu$ for its charge entropy rate, so $1-h_\nu=C_1>0$ (Appendix~\ref{ap:positive}). The spatial AEP supplies a set $\mathcal T_d$ of size $\le 2^{(h_\nu+\delta)d}$ carrying probability $1-e^{-\Omega(d)}$ for any fixed $\delta>0$.

Under $\mathsf N$ first generate the genuine $(Y,S,H_*)$ from the flag representation, with the unrevealed switches independent. Form $\Theta^1=H_*+U$ and draw $\Theta^2$ from its posterior given \emph{only} $Y$, independent of that representation conditionally on $Y$. Then
\[
 A-B=(H_*-\Theta^2)+U+W.
\]
Given the mask $E$, the translation $H_*-\Theta^2$ is independent of $(U,W)$: generate the bases, Haar $H_*$, observations and second draw before exposing the fair switches or the fresh noises. The translation may depend on $E$; the original mask need not be iid after conditioning on a particular $Y=y$.

\lead{A conditional typical-set test}
Write $h_+=\lim_d H(U+W\mid E)/d$. The masked-bit inequality gives $h_+\ge h_\nu+r(1-h_\nu)$ for any feasible positive extraction $r$. For existence and concentration use Section~\ref{sec:aep} on the joint raw column $(X^2-X^1+E_iL_i,E_i)$: it is iid in space, has finite small-order power sums, and the second-coordinate charge encodes the mask bijectively. Subtract the mask surprisal, which obeys an iid exponential concentration bound, from the joint surprisal. The result is exponential concentration of conditional surprisal around $h_+ d$. This step cannot be replaced by an inequality between two mean entropies.

Choose $0<3\delta<r C_1$. For any mask-dependent set of at most $|\mathcal T_d|$ charges, the average conditional mass of $U+W$ inside it is at most
\[
 e^{-\Omega(d)}+|\mathcal T_d|\,2^{-(h_+-\delta)d}=e^{-\Omega(d)}.
\]
Apply this bound also to the conditionally independent random translate of $\mathcal T_d$. The event $A-B\in\mathcal T_d$ has exponentially small null probability but probability tending to one under sharing. Binary data processing gives $D_2(\mathsf P\Vert\mathsf N)\ge \mathsf P(\mathcal T)\log_2[1/\mathsf N(\mathcal T)]-1$. Consequently $\liminf I(A;B\mid Y)/d>0$. Equation~\eqref{eq:ledger} yields $C_{K+1}>C_K$. At $K=0$ use $C_1>0$ directly. The positive constant may deteriorate with $p$ and $K$; this does not identify a sharp large-$K$ exponent.

\lead{Comparison with multi-view and coding results}
Rameshwar and Weinberger already study information rates of noisy views, large-view Chernoff behavior and multi-letter channels \cite{views}. Given $\Theta$, our ideal experiment really does have independent views. Given the payload it has one shared write noise, and its charge alphabet grows as $2^d$ before $K$ increases. The two distinctions matter: they leave the ceiling at $1-h$, and make strict consecutive \emph{limiting} gains a spatial problem. Bernoulli-part extraction \cite{weber}, concatenation \cite{forney}, likelihood-threshold converses \cite{vh}, reversible path comparisons \cite{gap} and conditioning on a mixture for outage \cite{outage} all precede this work. The specialization is how the same physical address and the same allowable observations yield a code, an exact-origin obstruction, and verifiable bounds on their separation.

\start{Two reports in a calibrated discrete Gaussian}
Set $u=0$, $a=1/16$, $T=1/(2\ln16)$, so $p(n)=a^{n^2}/Z$ on all of $\Z$. We can bound the two-report loss without estimating an entropy-rate limit or solving an infinite-dimensional optimization. Write
\[
 z_- =1+2a+2a^4,\qquad z_+=z_-+(200/99)a^9 .
\]
Geometric tail ratios give $z_-\le Z\le z_+$ and $\sum_{n\ge3}n^2a^{n^2}\le10a^9$ (subsequent ratios are $<1/100$ in both sums). As $z_+^{100}<2^{17}$, the exact entropy formula $H(p)=\log_2 Z+4\E n^2$ gives
\[
 H(p)\le \frac{17}{100}+\frac{8(a+4a^4+10a^9)}{z_-}<0.614867 .
\]
The charge is a function of $d$ digits, so $C_d\ge1-H(p)$ for every $d$. In the two-row raw lattice use the four directed edges below; each step is $(1,1)$:
\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
Edge origin & Endpoint & Unnormalized edge mass $Z^2t$\\\midrule
$(-1,0)$ & $(0,1)$ & $a$\\
$(0,-1)$ & $(1,0)$ & $a$\\
$(-1,-1)$ & $(0,0)$ & $a^2$\\
$(0,0)$ & $(1,1)$ & $a^2$\\\bottomrule
\end{tabular}
\end{center}
The shared central node spends $2a^2\le1$ and every other endpoint has sufficient mass. Hence $\rho_2\ge 2(2a+2a^2)/z_+^2>0.209864$. The unrounded rational envelopes certify
\begin{equation}
 C_d-c_{2,d}\ \ge\ C_d\rho_2\ >\ 0.08082\quad
 \text{bits per dry site at every }d,\qquad C-C_2>0.08082. \label{eq:floor}
\end{equation}
The limiting strict inequality follows from the \emph{same} rational lower bound, greater than $0.08082$ independently of $d$. This flow need not be optimal on the unbounded lattice.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}\toprule
$d$ & $C_d$ (exact charge) & $c_{1,d}$ & $c_{2,d}$ & $C_d-c_{2,d}$\\\midrule
1&0.49675&0.28305&0.37064&0.12611\\
2&0.46912&0.25133&0.33717&0.13195\\
4&0.44859&0.22434&0.30946&0.13913\\
5&0.44178&0.21432&0.29975&0.14203\\\bottomrule
\end{tabular}
\end{center}
\noindent\textbf{Small registers, same calibration.} Entries are bits/site, not extrapolations. Direct convolution uses integer masses for $|n|\le4$ and floating-point logs only at the entropy evaluation. The omitted one-site TV is $\le 2a^{25}/(1-a^{11})$. For three rows through $d=5$ joint TV is below $2.4\times10^{-29}$, negligible here by the finite-alphabet entropy bound $H_2(v)+v\log_2|\mathcal A|$. The analytic floor, not these finite numbers, establishes \eqref{eq:floor}.

\start{Missing exports and missing marks are different faults}
Let $K$ complete totals be scheduled. A lost export does not reset the counter, and the receiver knows which dates are missing. If at most $s$ totals can be lost, the guaranteed fixed-rate threshold is $C_{K-s}$. Indeed use a code for $j=K-s$ reports and the first $j$ survivors. Every fixed subset has the $j$-row ideal law for every word. The union over at most $\binom Kj$ bad subset decisions retains exponential maximal reliability, even for data-dependent losses. Conversely, one fixed pattern with $j$ survivors is permitted, so no higher rate is guaranteed.

For independent whole-export survival with probability $\lambda\in(0,1]$, let $J\sim\mathrm{Bin}(K,\lambda)$. Two possible summaries now disagree. With a fair input the limiting bits/site are $\E C_J$ because the labels have no information about the word. But for a single specimen and $R>0$ not equal to a threshold, the optimal limiting average success is
\[
                      \Pr(C_J>R).
\]
Use one code for the smallest favorable report count on every favorable pattern. The converse conditions on each unfavorable pattern. At a boundary the upper bound uses $\Pr(C_J\ge R)$; we do not resolve equality. In particular a zero-delivery event has probability $(1-\lambda)^K$ and permits only guessing the uniform message. Thus positive mean information does not imply positive-rate reliable communication from this one specimen. The deficit area of the \emph{mean} curve off half is $1/\lambda$: binomially average \eqref{eq:area} and use $\sum_{K\ge j}\Pr[\mathrm{Bin}(K,\lambda)=j]=1/\lambda$ for each $j$.

\lead{A mark was omitted, not an export}
A missing accepted elementary mark is still a physical move. Its contribution persists in all later totals. Unread unit contacts during a finite hold exposure likewise change the initial charge. If $E_{s,i}$ counts signed exposure and missed-read increments at site $i$ through date $s$, the exact observation is
\[
 O_s=g+Z_0-Q_d(X_{s\tau})+\sum_i w_i E_{s,i}.
\]
There is no independent-erasure interpretation for this additive error. For completeness, the block code still works if unread exposure is polynomial in $d$, read time and attempt rates are polynomial, and the union of all leak and blind sites is a fixed unknown set of size $o(d/\log d)$. Marks can be omitted adversarially on that support, without feedback on the physical rates. Equilibrium is unchanged by the unit Metropolis exposure. The joint endpoint coupling still holds, and total unsigned proposals are bounded by a fixed polynomial except with exponentially small probability. Normalize the virtual rows $B+X^0-X^s+E_s$ using a correspondingly larger polynomial carry bound. Although a single missed mark can change many lower canonical bits, it contaminates raw inputs in only one spatial block. Only $o(n)$ blocks are dirty; all other blocks have just the already allowed incoming shift. The outer code absorbs those extra hard errors. No decoder need know the dirty coordinates. This robustness result is for the specified coded payload and polynomial clocks; it is not an exact-origin guarantee.

\lead{Permanent exposure changes the experiment}
If the deepest genuinely active unread leak is at site $k$, the added contact weights generate exactly the subgroup $\cH_k$. In the limit of infinite exposure the surviving label is $P^k Q_d$, the suffix charge of length $d-k$. Relaxation within its fibers leaves capacity $d-k-h_{d-k}$ bits for the finite channel. One leaking tip therefore erases the infinite-hold plateau. Neither this statement nor a small microscopic gap by itself predicts the rate of finite-time message erasure.
\appendix
\start{Why a designed sparse array relaxes in polynomial time}\label{ap:gap}
Let $m$ be the number of active dry sites, $1\le m\le d$. A designed placement including the tip has read gap
\begin{equation}
 \gamma_{\rm read}\ge c_p\eta \exp[-A_p(1+d/m)]. \label{eq:gap}
\end{equation}
Partition all $d+2$ sites into $\lfloor(m+2)/3\rfloor$ disjoint patches as equal in length as possible. Select the first two sites and last site in each, using the two existing anchors in the first patch. These are at most $m$ new sites and the longest patch has $L=O(1+d/m)$. Drop crossing triples only for a lower bound on the Dirichlet form.

\lead{Physical path comparison on an unbounded space}
In a patch of length $L$ the first and last unit columns together with its internal triples form a square matrix of absolute determinant $|F_{L-1}|$, by the tridiagonal recurrence. It is odd. After adjoining the second unit, the quotient is killed by powers of two by induction on successive site generators. Being also of odd order, it is trivial. To express any unit displacement $e_j$, subtract $q e_2$ with $|q|\le|\det|$ to enter the original column lattice. Cramer's rule and Hadamard's inequality bound all remaining coefficients by $2\cdot 3^{L-1}$. Thus a signed physical word of length $k_L\le{\rm poly}(L)3^L$ implements that step.

Interleave repetitions of the signed columns at fractions $t/|c_i|$, $1\le t\le|c_i|$ for coefficient $c_i\ne0$. Each coefficient is within one of a common linear interpolation; each spatial row has sum of column magnitudes at most six. Each preterminal displacement is thus within six coordinatewise of the straight segment from zero to $e_j$. At start $x$, cyclically rotate the word to begin at a prefix maximizing $(x-u\mathbf1)\cdot v$ over preterminal prefixes. Unwrapped prefixes have nonpositive excess in this scalar product; wrapped ones have excess at most $(x-u\mathbf1)\cdot e_j$. Every resulting displacement has sup norm at most 15. Its energy $\|x+v-u\mathbf1\|^2/2$ is at most the larger unit-step endpoint energy plus $225L/2$, uniformly even on the unbounded tails. A fixed physical edge can now arise from at most $31^L$ starts, with at most $k_L$ visits per path. Telescoping with Cauchy--Schwarz costs another $k_L$. Metropolis conductances are proportional to the smaller endpoint mass. Comparison of each unit form therefore costs at most $2\eta^{-1}31^L k_L^2 e^{225L/(2T)}$. The one-site unit chain has a positive gap (geometric tail ratios bound the smaller half-line mass by a constant times the edge conductance; the finite middle costs a constant). Product variance tensorization, summing over the sites within a patch and then over disjoint patches, gives \eqref{eq:gap}.

\lead{A necessary count for full relaxation, not for reading}
On a dry uncontacted interval of length $g\ge2$ restart $w_1,\ldots,w_g$ locally. All interior triples and left entrances are neutral. Only two possible exits at the right can change its charge, with phases $v_1=2w_{g-1}-w_g$, $v_2=2w_g$. Of $2^g$ points $(kv_1,kv_2)$ on the two-torus, two lie in the same box of a $\lfloor\sqrt{2^g-1}\rfloor$ square grid per axis. Their difference gives a nonzero character with cost $O(2^{-g})$. Its variance is at least $1-|\E(-1)^X|^2$ because one digit has a half-turn coefficient. This Rayleigh test bounds the true gap above, even with strong remote contacts. A gap of $g\ge(d-m)/(m+1)$ exists. Thus $m=o(d/\log d)$ cannot achieve polynomial full relaxation; a fixed positive multiple of $d/\log d$ works with design and fixed or inverse-polynomial $\eta$. This is not a necessary number of sites for every message decoder.

\start{When the charge itself is wanted}
The fixed-$K$ code does not require reconstructing $\Theta$. There is nevertheless a direct, polynomial-time decoder for the held charge in the calibrated off-half model. After a burn, use observations $J$ from the same counter (no reset) spaced by $1/\gamma$. At level $j$ define $v_j(y)=\operatorname{sign}(p_j(y)-p_j(y+1/2))$, ties zero. Its equilibrium mean at the projected full charge is $\TV(p_j,p_j(\cdot+1/2))\ge C$. For a candidate lift $a$ of the correctly estimated predecessor of $\Theta$, evaluate $v_j(P^{d-j}J+a)$. For the true lift this is exactly the score of the physical endpoint, irrespective of the hidden starting charge; the alternative reverses its sign. Choose by the empirical mean and proceed. All levels use the same snapshots.

To implement the signs without a dense $2^d$ table, truncate and round $p$ to a dyadic rational $q$ of support $[-M,M]$ with $\TV(p,q)\le C/(8d)$. Here $M=O_p(1+\sqrt{\log d})$. A valid fixed positive lower bound for $C$ may be used. The score using $q_j$ still has mean at least $C/2$: changing the distribution and the sign comparison loses at most $4j\TV(p,q)$. For a queried address, descend through its binary bits. Propagate masses on pairs of integer carries; for each digit keep exactly transitions producing the required bit, and at the end sum over both free terminal integers. The norm bound in Section~\ref{sec:aep} gives only $O(j^2(M+1)^2)$ pairs per layer. Fixed common dyadic denominators and polynomial precision give polynomial bit cost for each query, including inner products with the counter values.

\lead{A real trajectory need not supply independent samples}
After a shift of $k$ binary ones the density relative to $\mu$ has $L^2$ norm $e^{k/(2T)}$, since $p(n-1)^2/p(n)=e^{1/T}p(n-2)$. After any allowed hold it has no greater norm. A burn of $[d/(2T)+\ln(2/\epsilon)]/\gamma$ makes marginal TV at most $\epsilon/4$. At stationarity a bounded score with mean $c\ge C/2$ fails the sign test on $s$ snapshots with probability at most $\exp[-s(1-e^{-1})c^2/48]$. For clarity, center and halve its negative to a function $v$ with $|v|\le1$. The positive skeleton $P_*$ loses $\alpha=1-e^{-1}$ on constants' orthogonal complement. Expand $e^{tv/2}P_*e^{tv/2}$ at zero; the remainder norm is bounded by $t^2e^t/2$. On a unit vector with centered part of norm $b$, the linear contribution is at most $t(2b+b^2)$ while the unperturbed loss is $\alpha b^2$. Completing the square for $0<t\le\alpha/2$ bounds the tilted norm by $1+3t^2/\alpha$. Apply exponential Markov, including the stationary endpoint factor by the bounded centered moment bound, at deviation $c/2$. A union bound over $d$ actual endpoint scores and transfer of the joint failure event from stationarity give charge error $\le\epsilon$ with $s=O_p(\log(d/\epsilon))$. This is a bound uniform over written words, not conditioning the trajectory on its unobserved charge.

For $\epsilon=e^{-ad}$ use $O_p(d)$ snapshots, not $O(\log d)$. Elapsed read time is $O_{p,a}(d/\gamma)$, polynomial for the designed array. If a fixed total per-sign rate $\Gamma$ is uniformly routed through $m$ sites, use $\eta=\Gamma/m$ in \eqref{eq:gap}. Time, number of active sites, number of exports, and bit cost of decoding are four different resources. Even this explicit protocol supplies no matching lower bound on physical read time. Under an independent random tip-forced placement with a vanishing site fraction one should not assume the tiled bound: at $m\asymp d/\ln d$, the longest dry run typically has order $(\ln d)^2$, rather than $O(\ln d)$.\footnote{For a uniform $m-1$ sample before a forced tip, the $m$ gaps form a uniform weak composition of $d-m$. A given gap is at least $t$ with probability $q(t)=\binom{d-1-t}{m-1}/\binom{d-1}{m-1}$. At $t=(1\pm\delta)(d/m)\ln m$, $\ln q(t)=-(1+o(1))tm/d$. The joint tail is $q(2t)\le q(t)^2$, so first and second moments bracket the maximum.}
\start{Why an off-half Gaussian has positive rate}\label{ap:positive}
We give the entropy-deficit argument because finite nonuniformity of $p_d$ need not imply $h<1$. For an integer digit law of finite variance whose characteristic function $\phi(t)=\E e^{2\pi itX}$ has no zeros on the circle, we prove $\limsup H(Q_N)/N<1$. This argument applies to $p$ and to the folded law with characteristic function $|\phi|^2$. For the discrete Gaussian set $q=e^{-1/(2T)}$, $z=e^{2\pi i t}$. By the Jacobi triple product, up to a positive constant the characteristic function is
\[
 \prod_{j\ge1}(1+q^{2j-1-2u}z)(1+q^{2j-1+2u}z^{-1}).
\]
Its only possible unit-circle zero is $z=-1$ and it occurs precisely at $u\in 1/2+\Z$. At other offsets $\inf|\phi|>0$ and $\log|\phi(t)|\ge-c\,\|t\|^2$, where $\|t\|$ is distance to the nearest integer; use the variance expansion at zero and compactness elsewhere.

\lead{A nearly localized character on an open register}
Let $\lambda=e^{i\kappa}$ with $\cos\kappa=1/4$. For an integer polynomial $F(z)=\sum_{j\ge0}f_jz^j$, start $x_{-1}=x_0=0$ and solve $2x_{j+1}-x_j+2x_{j-1}=f_j$. The phases modulo one define a genuine character on $\cH_N$ for arbitrary $N$: the pairing with dry digits annihilates the complete move presentation. With $f_0=1$, $x_1=1/2$. Beyond the forcing core of length $\ell=\deg F+2$ there is a free sinusoid bounded by $c_\kappa\alpha$, where $\alpha=|F(\bar\lambda)|$; this follows by summing the impulse responses $\sin[(j-i)\kappa]/(2\sin\kappa)$. Pad by zeros to translate the pulse to any later site.

Start $F=(1+z^2)^n$. Then $\alpha=2^{-n}$, $\ell=2n+2$, and core energy $\mathcal E=\sum_{j=1}^{\ell}\|x_j\|^2\le\ell/4$. Improve the pulse by replacing $F$ with $(1-z^r)F$. For $R=\lfloor\alpha^{-2}\rfloor$, choose the largest continued-fraction denominator $q_0\le R$ of $\kappa/(2\pi)$; $|1-\lambda^{q_0}|\le 2\pi/R$ by the next denominator. The angle is irrational since a root of unity cannot have nonintegral rational trace $\lambda+\lambda^{-1}=1/2$. Put $r=q_0\lceil\ell/q_0\rceil$. The original and translated cores are disjoint, $\ell\le r<\ell+q_0$, and
\[
 \alpha'\le O(\lceil\ell/q_0\rceil)\alpha^3,\qquad
 \ell'\le 2\ell+q_0,\qquad
 \mathcal E'\le 2\mathcal E+O_\kappa(\ell\alpha+r\alpha^2).
\]
For the energy estimate, in the translated core the old tail changes squared distance by $O_\kappa(\alpha)$ per term, and the intervening tail costs $O_\kappa(r\alpha^2)$. At each fixed iteration depth $k$ and sufficiently large $n$ the denominators are nondecreasing: initially $\ell/q_0=O(n+1)$, and the length recursion preserves $O_k(n+1)$ for this ratio as $\alpha$ shrinks. Induction now gives
\[
 \alpha_k\le {\rm poly}_k(n)2^{-3^k n},\quad
 \ell_k\le {\rm poly}_k(n)\alpha_k^{-2/3},\quad
 \mathcal E_k\le 2^k(n+1)/2+O_k(1).
\]
Here the length estimate follows from $\ell'\le 2\ell+\alpha^{-2}$ and the cubic upper bound; it does not require a lower Diophantine bound. In particular $\ell_k\alpha_k=o(1)$ for fixed $k$. The tail is never asserted to vanish. The small, nonzero tail is why testing a single character alone does not yield an entropy-rate deficit.

\clearpage
\lead{Many translates pay for the block boundaries}
Let $N=\lfloor1/\alpha_k\rfloor$. Use all $N-\ell_k+1$ placements containing the core, with no periodic wrap. At each placement $t$ the character $\chi_t$ has mean $m_t=\prod_j\phi(x_j^{(t)})$. The squared-distance tail energy is $O(N\alpha_k^2)$. Take $k$ fixed sufficiently large relative to $c$: the ratio between the core-energy bound and $\ln N$ is $O((2/3)^k)$ as $n\to\infty$, so $\min_t|m_t|\ge N^{-1/24}$. Also $\ell_k\le N^{2/3+o(1)}$.

Use the statistic $Y_N$ equal to the average of $\chi_t/m_t$. Under the digit law $\E Y_N=1$. Its variance tends to zero. For disjoint cores the normalized mixed second moment differs from one by $o(1)$ uniformly: at each digit,
\[
 |\phi(u-v)-\phi(u)\overline{\phi(v)}|\le
 4\pi^2\operatorname{Var}(X)\|u\|\|v\|
\]
by the independent-copy variance identity and Cauchy--Schwarz. Divide by the two means bounded below in modulus at each site and multiply; the sum of relative errors is $O(\ell_k\alpha_k+N\alpha_k^2)=o(1)$. Overlap pairs cost at most $O((\ell_k/N)N^{1/12})=o(1)$. This normalization accommodates complex means and the slightly different one-sided tail lengths.

Under uniform measure on $\cH_N$, expand the 32nd absolute moment. In a surviving signed product no core is isolated: its first phase would be $\pm1/2+O(32\alpha_k)$, not integral, at its first site. A nontrivial character has Haar mean zero. An overlap graph of 32 placements without an isolated vertex has at most 16 components; for $b$ components there are $O(N^b(2\ell_k+1)^{32-b})$ tuples, choosing root sites and the remaining placements along a spanning forest. The reciprocal means contribute at most $N^{32/24}$. Normalization by the number of tuples therefore gives
\[
 \Pr_{\rm Haar}(|Y_N|>1/2)\ \le\ O\!\left(N^{32/24}(\ell_k/N)^{16}\right)
       \le N^{-4+o(1)}.
\]
Under the true law the event has probability tending to one. Binary data processing gives $N-H(Q_N)\ge(4-o(1))\log_2 N$ on this sequence. This is a logarithmic finite-size loss, \emph{not yet} a positive per-site loss. The block descriptors of Section~\ref{sec:aep} at length $N$ have two terminal integers, each of mean absolute magnitude $O(N)$, so $H(T_b)\le2\log_2 N+O(1)$. Fix one sufficiently large $N$ where $H(Q_N)+H(T_b)<N$. Repeating independent blocks now gives
\[
 \limsup_{d\to\infty}H(Q_d)/d
 \ \le\ [H(Q_N)+H(T_b)]/N\ <1.
\]
Applied to $\phi$ and $|\phi|^2$, this proves both $C>0$ and $C_1>0$ at every fixed off-half Gaussian calibration. Neither the certificate length nor the deficit is uniform near balance.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} Two later Palomar registrations cover the \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-11-000057&version=1}{positive full-charge capacity and entropy deficit (P1)} and \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-13-000037&version=1}{metered storage and readout with both ideal comparisons (P6)}. Both are included in \href{https://github.com/LeanPool/lean-pool/pull/1397}{merged Lean Pool PR~\#1397}. The successive-report limit and strict increases of Section~8 have separate local Lean checks. Section~9 is outside this formal coverage update.
\par

\clearpage\section*{Scope of the finite formalization}
The companion contains 31 Lean modules and an inventory of 137 public theorems; each module was compiled and kernel-replayed, and the recorded transitive axiom sets use only standard Lean axioms. The scopes are different from the analytic limits above:
\begin{itemize}\setlength{\itemsep}{2pt}
\item Integer-address bijection, deletion, its two-point kernel, neutral moves and signed-current identities hold for arbitrary depth and finite marked paths. They do not assert stochastic mixing.
\item Finite independent columns with rational masses and weighted diagonal edges realize the genuine posterior/list bounds on the actual address; a real randomized exact-origin rule cannot beat the stated product bound. A rational nine-node ternary example has optimal flag mass $17/81$ \emph{within the matching problem}, not optimal Gaussian decision success.
\item Finite nonnegative normalized charge laws give the shared-write identity, the consecutive-information identity, and the partial deficit sum with its residual. Positive nonconstant laws yield strict finite-depth gains at every $K$. The labeled independent thinning identity and all-lost one-specimen obstruction are also finite theorems. One biased binary raw law yields the explicit necessary $d\le 4\epsilon\,3^K$ for exact fair-origin success $1-\epsilon$, $\epsilon\le1/2$.
\item The four-edge feasibility and rational comparisons used in \eqref{eq:floor} are checked. The Gaussian tail argument, the masked-bit Shannon comparison for the unbounded model, and the transfer to its positive per-site floor are analytic, \emph{not} a Lean theorem about the unbounded Gaussian.
\end{itemize}
\noindent The block AEP, the physical gap and clock, the operational thresholds, the spatial strict-gain test and the infinite deficit area are mathematical arguments in this paper, not corollaries of running a finite control. No measured hardware parameters or lower bound for an optimal arbitrary event-time reader are supplied.

\end{document}